\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Alternating FK arms and repeated crossings by a chordal interface},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, alternating arms, Dobrushin boundary conditions, chordal SLE, arm exponents}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\arm}{\pi_{2j}}
\newcommand{\Ko}{K_{2j}^{\mathrm{o}}}
\newcommand{\Kc}{K_{2j}^{\mathrm{c}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Alternating FK arms and repeated crossings\\by a chordal interface}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25133752}}
\begin{document}
\maketitle
\begin{abstract}
Alternating arms across a bulk annulus can belong to clusters far from the boundary. How likely is a single exploration interface to traverse the annulus as many times as there are arms? For critical square-lattice FK with $1<q<4$ and fixed $j\ge1$, we prove that the probability of $2j$ traversals by the Dobrushin interface in a marked disc is at least a constant times the plane $2j$-arm probability, with fixed changes of radii. An inner circuit joins all the primal arms, so one outward connection attaches them all to the wired arc. We use Li's rectangular separation lemma to make this connection and attach the dual arms separately. Assuming chordal convergence and a converse implication from traversals to arms on a smaller annulus, we show that the uniform lattice arm exponent and the logarithmic crossing exponent of chordal SLE exist together and agree. The comparison leaves the general values for four or more arms undetermined.
\end{abstract}

\section{From bulk arms to a single interface}

Fix $1<q<4$ and an integer $j\ge1$. Write $\phi$ for the critical plane random-cluster measure on $\Z^2$ with cluster weight $q$ and edge parameter $\sqrt q/(1+\sqrt q)$. A dual edge is open when its primal edge is closed. Write $\Lambda_r=[-r,r]^2$ and
\[
 \arm(r,R)=\phi[A(r,R)],
\]
where $A(r,R)$ requires $2j$ disjoint paths crossing the square annulus between $\partial\Lambda_r$ and $\partial\Lambda_R$, alternating in cyclic order between primal-open and dual-open. We use the corresponding dual boundaries and count actual paths of edges throughout. Radii in $\arm$ are in lattice units. Take $r_*$ to be a positive microscopic cutoff for this arm sequence as in \cite[Section~6]{dmt}.

Fix distinct marks $a,b$ on the unit circle. Use the usual inner square-lattice approximations $D_N$ of the unit disc $\D$ at mesh $1/N$, with simple nearest-neighbour polygonal boundaries. Use counterclockwise parametrizations of the polygons and circle that take $0,1/2$ to the corresponding marks and differ uniformly by $O(1/N)$. The counterclockwise boundary arc from $a_N$ to $b_N$ is free ($F$), the other wired ($W$). Identify the vertices of $W$, including both marks, and declare its boundary edges open for the interface drawing. Edges on $F$ remain random. Write $\phi_N$ for this Dobrushin law and $\eta_N$ for its medial strand from $a_N$ to $b_N$ separating the primal wired arc from the dual wired arc along $F$. We keep the order of visits at a twice-used medial vertex, with the pairing prescribed by the edge state.

For $0<s<S$, let $\Ko(s,S)$ be the event that a continuous curve on $[0,1]$ has $2j$ closed time intervals with disjoint interiors, each containing a point of modulus $<s$ and a point of modulus $>S$. Either direction counts. Let $\Kc(s,S)$ use $\le s$ and $\ge S$. The intervals may share endpoints. These events record repeated traversals of one ordered curve.

\begin{theorem}[Discrete attachment]\label{thm:attach}
Fix $0<L<1/32$ and put $R=\lfloor LN\rfloor$. There are $c_E>0$ and integers $N_0,r_0$ such that for every $N\ge N_0$ and integer $r_0\le r\le R/32$,
\begin{equation}\label{eq:E}
 \phi_N\{\eta_N\in\Kc(2r/N,R/(2N))\}\ \ge\ c_E\,\arm(r,R).
\end{equation}
The constant and cutoffs may depend on $q,j,L,a,b$.
\end{theorem}

For the comparison with a continuum curve, let $\eta$ be chordal $\mathrm{SLE}_\kappa$ from $a$ to $b$ in $\D$, where $\kappa=4\pi/\arccos(-\sqrt q/2)\in(4,6)$. We make two inputs explicit.

\begin{description}
\item[(H)] Along the full sequence, $\eta_N$ converges in law to $\eta$ in the uniform metric modulo increasing reparametrization. The distance is the infimum of the uniform distances over increasing homeomorphisms of $[0,1]$, with zero-distance curves identified.
\item[(X)] For fixed $0<8s\le S<1/32$ and sufficiently large $N$, $2j$ traversals by $\eta_N$ in $\Ko(s,S)$ imply actual alternating arms $A(2sN+O(1),SN/(2\sqrt2)+O(1))$ in the lattice disc after rescaling to lattice units. The errors allow bounded lattice rounding.
\end{description}

For (H), see the disc case of the unrefereed OpenAI preprint \cite[Theorem~1.1(i), (1.3)--(1.4)]{oai}. The cropped-arm input is the form of the territorial counting argument of \cite[Lemma~12.3]{oai} needed here. The strict excursions allow disjoint radial subarcs after rounding the medial pairings inside the radial margins. The factors in (X) leave room for a further crop and for passing from circles to squares. We keep both inputs as hypotheses.

\begin{theorem}[Comparison and exponents]\label{thm:R}
Assume \textup{(H)} and \textup{(X)}. Fix $0<\rho<1/128$ and write $p_j(\varepsilon)=\PP\{\eta\in\Ko(\varepsilon,\rho)\}$. There are constants $c,C,\varepsilon_0>0$ depending only on $q,j,a,b,\rho$ such that for $0<\varepsilon<\varepsilon_0$,
\begin{equation}\label{eq:R}
 c\,p_j(\varepsilon)
 \le\liminf_{N\to\infty}\arm(\lceil\varepsilon N\rceil,N)
 \le\limsup_{N\to\infty}\arm(\lceil\varepsilon N\rceil,N)
 \le C\,p_j(4\varepsilon).
\end{equation}
For each finite $x$, the two asymptotics below imply one another.
\begin{align}
 p_j(\varepsilon)&=\varepsilon^{x+o(1)} &&(\varepsilon\downarrow0),\label{eq:ce}\\
 \arm(r,R)&=(r/R)^{x+o(1)} &&(R/r\to\infty,\ \text{uniformly in integers }r\ge r_*).\label{eq:le}
\end{align}
\end{theorem}

For $j=1$ the curve event is a disc hit, giving $x=1-\kappa/8$ under the stated assumptions. The logarithmic two-arm result and a stronger comparison up to constants are stated in \cite[Lemma~5.5 and Proposition~7.3]{natural}. At $q=2$ the four- and six-arm values $35/24$ and $10/3$ are treated separately by methods with two and three interfaces, respectively \cite[Theorem~1]{four}, \cite[Theorem~A]{six}. For general $q$ and $j\ge2$, \eqref{eq:R} leaves the repeated-crossing estimate for a single SLE to be determined.

\paragraph{Why the attachments suffice.}
Arm separation gives room near an annular boundary. For instance, Gassmann, Manolescu and Mohanarangan \cite[Theorem~8]{gmm} give separation even conditional on configurations away from the target boundary. To force repeated traversals by the distinguished strand, we need to place every primal arm in the cluster reaching $W$ and every dual arm in the dual cluster reaching $F$. An inner circuit allows all primal arms to share one outward connection. We localize the arms by \cite[Proposition~6.5]{dmt} and apply Li's separation lemma \cite[Lemma~D.3]{li} across one rectangle. Keeping only an extreme primal connection and all dual connections lets us extend the two colours on opposite sides. The connectors in Li's lemma may go back across the edge of the rectangle. We never require a path from an original endpoint to stay on one side of that edge.

\section{Attaching the arms}

We work in lattice units. We use the following estimates of Duminil-Copin, Manolescu and Tassion \cite{dmt}. Their Theorem~1.2 gives a uniform positive lower bound for a crossing of a simply connected discrete quad of bounded extremal distance under every boundary condition. We use this estimate also for dual crossings by critical duality. By \cite[(2.4)]{dmt}, the probability of any event supported in $\Lambda_t$ is comparable under $\phi$ and under a law in a domain containing $\Lambda_{2t}$. Indeed, condition outside $\Lambda_{2t}$ in both laws and compare each induced boundary condition to free. By \cite[Proposition~6.3]{dmt}, for $r_*\le u<v<w$,
\begin{equation}\label{eq:qm}
 Q^{-1}\arm(u,v)\arm(v,w)\le\arm(u,w)\le Q\arm(u,v)\arm(v,w)
\end{equation}
with $Q\ge1$ fixed. For any fixed ratio greater than one, the arm probabilities are bounded below uniformly in scale. Force crossings successively in disjoint narrow radial strips of alternating colours, conditioning on the exterior of each strip. At the finitely many smaller admissible scales use finite energy. In particular fixed-factor changes of radii with room between the rims cost bounded factors by \eqref{eq:qm}.

\subsection{A common rectangle for the outer ends}

Let $B$ be a rectangle of width $8h$ and height $h$ in the track coordinates of \cite{li}. For each $\nu>0$, Li's Lemma~D.3 and the definitions on pp.~165 and 167 give $\delta\in(0,1)$ and $h_0$ such that for $h\ge h_0$, under every boundary condition on the doubled rectangle $2B$, the following property holds with probability at least $1-\nu/4$. Any sequence of disjoint alternating bottom-to-top crossings of $B$ has replacement crossings in $B$ of the same respective colours with the same respective bottom endpoints. Set
\[
 w=\delta h,\qquad d_0=\delta^{3/4}h,\qquad \ell=\sqrt\delta\,h .
\]
The new top endpoints are at least $\ell$ apart and at least $\ell$ from the corners. For each such endpoint, with tangential coordinate $x$, write $d$ for outward distance above the top. There is a horizontal crossing of the same colour in
\begin{equation}\label{eq:fence}
 [x-w,x+w]\times[d_0,\ell]
\end{equation}
connected to the replacement crossing inside the full square of half-side $\ell$ about $(x,0)$. We call this property of $B$ separability. We use physical grid distances, with the fixed conversion from track indices on the regular square lattice and bounded rounding at primal and dual boundaries.

Set $s=\lfloor r/2\rfloor$. Prescribe $2j$ disjoint positive-length landing intervals along the part $3R/4<x<9R/10$ of the top side of $\Lambda_R$, separated by fixed positive fractions of $R$. Take inner intervals on $\partial\Lambda_s$ in matching counterclockwise order, again with fixed proportions. Let $A_{\rm loc}$ require alternating arms across $(s,R)$ with these endpoints. By \cite[Definition~6.4 and Proposition~6.5]{dmt} and \eqref{eq:qm},
\[
 \phi(A_{\rm loc})\ge c_0\arm(s,R)\ge c_1\arm(r,R).
\]

Choose an upward track normal $v=(\sin\theta,\cos\theta)$ with $0\le\theta\le\pi/4$. Take the top of $B$ on the cut $v\cdot z=T$ with $T=0.9R+O(1)$, height $h=0.4R+O(1)$, and tangential centre within bounded distance of the normal axis. The two track directions have the same conversion to lattice units. The tangential projection of $\Lambda_R$ has width at most $2\sqrt2 R<8h$ for large $R$. The chosen landing intervals are above the cut since $(3/4)\sin\theta+\cos\theta\ge1$, and $\Lambda_r$ lies below the bottom of $B$.

Stop the disjoint arms at their first hits of the cut. Their portions from the last bottom contact before that hit are crossings of $B$. The cut is one segment of the boundary of the truncated square, so the order of contacts there agrees cyclically with the order on the inner square. The bottom-to-top portions preserve linear order. Thus their colours alternate along the bottom, including when the cyclic list is cut at a different index. We may use the corresponding primal and dual track boundaries and resolve contacts by a microscopic deformation in this order argument.

The bottom of $2B$ has projection $T-3h/2=0.3R+O(1)>\sqrt2 R/8$. The event $A(s,\lfloor R/8\rfloor)$ is consequently measurable outside $2B$. Since $A_{\rm loc}$ implies this event, conditioning on the exterior of $2B$ gives
\[
 \phi(A_{\rm loc},\ B\text{ fails separability})
 \le(\nu/4)\arm(s,\lfloor R/8\rfloor)
 \le C_1\nu\,\arm(r,R).
\]
The last step shortens the inner end to $r$ and uses \eqref{eq:qm} at the outer end. Choose $\nu$ so that $C_1\nu<c_1/2$, then choose Li's parameters and finally increase the scale cutoffs. The good intersection thus has probability at least $(c_1/2)\arm(r,R)$, even when the arm event is rare.

\subsection{Keeping only the necessary connections}

On this intersection apply separability to the bottom-to-top portions. The replacements attach to the original paths at their bottom contacts. Opposite colours cannot cross. Two crossings of the same colour with an opposite-colour crossing between them at the bottom stay on opposite sides of that separator. Thus the new top contacts still alternate in order. One extreme is primal since there are $2j$ contacts. Keep the replacement, connector and horizontal crossing for this extreme primal arm and for every dual arm. Drop those requirements for every other primal arm.

Partition the top edge into predetermined bins of width at most $w/16$, taking full widths except possibly at the ends. Record the selected side, the retained bins and their association to the original arms. Only boundedly many choices are possible, in terms of $j,\delta$. For a fixed choice define $G$ by the existence of the following witnesses.
\begin{itemize}
\item Disjoint paths of alternating colours run to the cut inside $\Lambda_R$ below the cut. Primal paths start at $\partial\Lambda_s$ and avoid its interior. Dual paths start at $\partial\Lambda_r$ and avoid its interior. The order is alternating across their common annulus.
\item For the selected primal path and all dual paths, a crossing of $B$ of matching colour shares a bottom contact with the corresponding path and ends in the recorded top bin. It has the crossing \eqref{eq:fence} and its connector as above. These retained top contacts have the stated separation from each other and the corners, with the selected primal contact extreme on the specified side.
\end{itemize}
The good intersection supplies such witnesses. Crop each original dual path at its last contact with $\partial\Lambda_r$ before the cut. Its last bottom contact with $B$ is later, since $\Lambda_r$ is below $B$. For at least one fixed choice, therefore, $\phi(G)\ge c_2\arm(r,R)$. We fix this choice before sampling in the disc. The event $G$ depends only on edges in $\Lambda_{3R+O(1)}$, whose double lies inside the lattice disc since $L<1/32$. Interior comparison gives
\begin{equation}\label{eq:G}
 \phi_N(G)\ge c_3\arm(r,R).
\end{equation}
The event $G$ imposes neither the full separability event nor the original landing conditions.

\begin{lemma}\label{lem:join}
With probability at least $c_4\arm(r,R)$ under $\phi_N$, there are actual alternating arms across $(r,\lfloor9R/16\rfloor)$ with every primal arm connected to $W$ by an open path and every dual arm connected to $F$ by a dual-open path.
\end{lemma}

\begin{proof}
Orient the tangential coordinate so that the retained primal contact is leftmost. Denote its bin centre by $z_P$ and the dual bin centres by $z_i$. Require vertical crossings of matching colour in strips with respective horizontal intervals
\[
 [z_P-3w/4,z_P-w/2],\qquad
 [z_i+w/2,z_i+3w/4],
\]
all extending from $d=d_0/2$ to $d=\ell+w$. Each contact differs from its bin centre by at most $w/32+O(1)$. Hence the strip lies strictly inside the horizontal range of its target \eqref{eq:fence} and its crossing meets that horizontal crossing. If $x_P,x_i$ are the actual contacts, then $x_i-x_P\ge\ell-O(1)$. Consequently the primal strip is to the left of every dual connector square and the dual strips are to the right of the primal connector square, with margins of order $w$. The shifts are essential here since the allowed connector squares have half-side equal to the guaranteed separation.

Join the dual strips by a horizontal dual crossing in the band $\ell+w/4<d<\ell+3w/4$. Extend the rectangle past the extreme dual strips by a strip width on either side, staying to the right of the primal strip. Its crossing meets every dual strip. Continue it outwards by a transverse dual crossing and continue the primal strip separately, using transverse overlaps at each junction. Beyond depth $\ell$ there are no connector requirements. Run the two disjoint strips above the cut until they leave $\Lambda_{3R+O(1)}$. Outside that square, lead them to compact subarcs of $W$ and $F$ respectively. To see that this is possible, cut the remaining annulus along a simple primal corridor to $W$. The dual exit can be joined to $F$ in the resulting rectangle. Choose polygonal paths, thicken them disjointly and use transverse terminal quads reaching the actual boundary arcs. The smooth disc, fixed marks, fixed $L$ and finitely many normalized bin choices allow positive widths in disc units uniformly for large $N$. These connections require only boundedly many quads of bounded extremal distance.

At the inner end require an open primal circuit around $\Lambda_s$ in the annulus between $5r/8$ and $3r/4$, using overlapping rectangle crossings. It meets every primal witness, joining all of them to the selected one. The dual witnesses in $G$ stay outside $\Lambda_r$.

Let $B_P,B_D$ be the sets of underlying primal edge variables in the prescribed primal and dual quads, and let $C_P,C_D$ be the corresponding crossing events. The two sets are disjoint. With the exterior of $B_P$ fixed, $G$ is increasing in $B_P$. Indeed, the original paths and replacement crossings stay below the cut, the dual connectors and targets avoid the shifted primal strip and its continuation, and the dual paths avoid the circuit collar. Opening edges in $B_P$ thus preserves every dual witness and can only help the primal ones. Likewise $G$ is decreasing in $B_D$. These properties hold for every allowed choice of the witnesses in the bins.

Condition on the exterior of $B_P$. Under the induced FK law, positive association gives a lower bound on the probability of $G\cap C_P$ by the product of their conditional probabilities. The second factor is bounded below by a constant $c_P>0$ by positive association for the list of primal crossings and the uniform crossing estimate for each quad, conditioning if necessary on its own exterior. Integrate and repeat on $B_D$, where $C_P$ is fixed and both $G$ and $C_D$ are decreasing. We obtain
\[
 \phi_N(G\cap C_P\cap C_D)\ge c_D\phi_N(G\cap C_P)
 \ge c_Dc_P\phi_N(G).
\]
All crossing estimates are under exterior conditioning only. Finally, the cut is at max-norm distance at least $T/\sqrt2-O(1)>9R/16$ from zero. The original disjoint witnesses have proper subpaths across the claimed common annulus, and retain their cluster connections. Now use \eqref{eq:G}.
\end{proof}

\subsection{Why the distinguished strand crosses each sector}

\begin{proof}[Proof of Theorem~\ref{thm:attach}]
Round the medial pairings in tiny discs so a double visit becomes two disjoint arcs. Include a collar at the boundary with the prescribed primal and dual rims and round boundary contacts there. The distinguished strand becomes a simple crosscut of a slightly enlarged disc. The perturbation is $O(1/N)$ in disc units and preserves visit order. In the thickened embedding an open path reaching $W$ stays on the wired side of this crosscut, since it cannot cross the strand. A dual-open path reaching $F$ stays on the other side.

Use Lemma~\ref{lem:join}. Cut the arms to simple proper subpaths from the last inner contact before the first outer contact to that outer contact. With microscopic adjustments of the rims for transversality, these paths divide the annulus into $2j$ sectors. The inner end of each sector joins arms on opposite sides of the crosscut. It therefore meets the crosscut an odd number of times. No strand component in the sector can escape through a lateral arm, and a component returning to the inner end accounts for two intersections. Some component must join the inner and outer ends. The resulting time intervals in distinct sectors have disjoint interiors. The inner endpoints have Euclidean radius at most $\sqrt2 r+O(1)<2r$ in lattice units and the outer ones at least $9R/16-O(1)>R/2$. These margins absorb the rounding, proving \eqref{eq:E}.
\end{proof}

\section{Comparison at a fixed outer radius}

\begin{proof}[Proof of Theorem~\ref{thm:R}]
The event $\Ko(s,S)$ is open in the curve metric, by retaining finitely many strict witnesses. The event $\Kc(s,S)$ is closed. Choose uniformly converging representatives and pass to a subsequence along which the ordered interval endpoints and all witness times converge. Each limiting interval still contains both witnesses and cannot collapse since $s<S$. Their interiors remain disjoint. The arguments also show invariance under zero-distance changes of representative.

\paragraph{From the curve to arms.}
Fix $0<\varepsilon<\rho/32$ and let $r=\lceil\varepsilon N\rceil$. By (H) and the open-set inequality,
\[
 p_j(\varepsilon)\le\liminf_{N\to\infty}
 \phi_N\{\eta_N\in\Ko(\varepsilon,\rho)\}.
\]
Put $\lambda=\rho/(2\sqrt2)$. By (X) the discrete event gives arms between radii $2\varepsilon N+O(1)$ and $\lambda N+O(1)$. Shorten to the annulus with radii $u=\lceil3\varepsilon N\rceil$ and $v=\lfloor\lambda N/2\rfloor$. For all sufficiently large $N$ these are ordered, and interior comparison bounds the discrete event probability by $C_2\arm(u,v)$. By \eqref{eq:qm},
\[
 \arm(r,N)\ge Q^{-2}\arm(r,u)\arm(u,v)\arm(v,N)\ge c_5\arm(u,v).
\]
The two end ratios are bounded independently of $\varepsilon$. This proves the first bound in \eqref{eq:R}.

\paragraph{From arms to the curve.}
Take $L=4\rho$, $R=\lfloor4\rho N\rfloor$. For the same fixed $\varepsilon$ and all sufficiently large $N$, the hypotheses of Theorem~\ref{thm:attach} hold and
\[
 c_E\arm(r,N)\le c_E\arm(r,R)
 \le\phi_N\{\eta_N\in\Kc(3\varepsilon,3\rho/2)\}.
\]
Indeed $2r/N\le3\varepsilon$ and $R/(2N)\ge3\rho/2$ eventually. By the closed-set inequality in (H), the upper limit on the right is at most $\PP\{\eta\in\Kc(3\varepsilon,3\rho/2)\}\le p_j(4\varepsilon)$. Both bounds thus use the same outer radius $\rho$ for SLE.

\paragraph{Passing from fixed ratios to all scales.}
Assume \eqref{eq:ce}. Given $\tau>0$, use \eqref{eq:R} with $\varepsilon=1/m$ and restrict to $N=mn$. For every sufficiently large fixed integer $m$ there is $n_0(m)\ge r_*$ such that for all integers $n\ge n_0(m)$,
\[
 m^{-x-\tau}\le\arm(n,mn)\le m^{-x+\tau}.
\]
Indeed the bounds for the lower and upper limits hold with $\tau/2$ for large $m$, since changing $1/m$ to $4/m$ and inserting constant factors leaves the logarithmic exponent unchanged.

For $r\ge n_0(m)$ let $k=\lfloor\log_m(R/r)\rfloor$. When $k\ge1$, monotonicity in $R$ and iteration of \eqref{eq:qm} over the complete blocks up to $m^kr$ and $m^{k+1}r$ give
\[
 Q^{-k}m^{-(k+1)(x+\tau)}
 \le\arm(r,R)\le Q^{k-1}m^{-k(x-\tau)} .
\]
The error in $\log\arm(r,R)/\log(r/R)$ is bounded by $\tau+\log Q/\log m$ plus a term $O(\log m/\log(R/r))$ from the end block. For the finitely many $r_*\le r<n_0(m)$, the factors $\arm(r,n_0(m))$ are positive. Equation~\eqref{eq:qm} compares $\arm(r,R)$ to $\arm(n_0(m),R)$ up to fixed factors for this $m$, and the logarithmic denominators differ by a bounded amount. Let $R/r$ tend to infinity, then $m$ tend to infinity and $\tau$ decrease to zero. This proves the uniform statement \eqref{eq:le}.

Conversely, assume \eqref{eq:le}. For any $\tau>0$, all sufficiently small $\varepsilon$ and then all sufficiently large $N$, its power bounds apply at both $\lceil\varepsilon N\rceil$ and $\lceil\varepsilon N/4\rceil$ with outer radius $N$. Apply the first inequality of \eqref{eq:R} at $\varepsilon$ and the last at $\varepsilon/4$ to obtain
\[
 C^{-1}(\varepsilon/4)^{x+\tau}\le p_j(\varepsilon)
 \le c^{-1}\varepsilon^{x-\tau}.
\]
This gives \eqref{eq:ce}.
\end{proof}

\paragraph{Two arms.}
For $j=1$ the two intervals can be taken as $[0,t]$ and $[t,1]$ for any time $t$ with $|\eta(t)|<\varepsilon$, since both endpoints lie outside the outer circle. Conversely either interval supplies a hit. By the Euclidean one-point estimate of Lawler and Rezaei \cite[Theorem~2.3, (12)]{lr},
\[
 \PP\{\operatorname{dist}(0,\eta)\le\varepsilon\}
 \sim c_\kappa G_{\D}(0;a,b)\,\varepsilon^{1-\kappa/8}
\]
with positive finite coefficient. Bounding the strict hit between the closed hits at $\varepsilon/2$ and $\varepsilon$ gives \eqref{eq:ce} for $x=1-\kappa/8$. Under (H) and (X), Theorem~\ref{thm:R} recovers this lattice exponent. For more traversals, one visit alone no longer provides the requisite excursions to the outer circle.

\end{document}